\documentclass[a4paper,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A counterexample to Plurality is Stablest for many candidates},
  pdfauthor={Yutong Zhang and Yaoran Yang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\p}{\mathbb P}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\argmax}{\operatorname*{arg\,max}}
\newcommand{\tail}{\overline\Phi}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\title[A counterexample to Plurality is Stablest]{A counterexample to Plurality is Stablest for many candidates}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 21, 2026}

\begin{document}
\begin{abstract}
We disprove the positive-correlation cases of the Plurality is Stablest
and Standard Simplex conjectures. For every fixed $0<\rho<1$ and all
sufficiently large $q$, we construct exactly balanced deterministic
voting rules with arbitrarily small coordinate influences whose noise
stability exceeds the limiting stability of $q$-candidate plurality.
In Gaussian space, $q-1$ independent scores compete for the maximum.
The last candidate wins on the lowest $1/q$ fraction of maxima.
At $\rho=1/2$ this construction works whenever $\log(q-1)\ge 2000$.
For each fixed $0<\rho<1$, reserving a fixed fraction of the labels
gives a stability ratio of at least $1+\kappa_\rho$ over plurality
for all sufficiently large $q$, with $\kappa_\rho>0$.
\end{abstract}
\maketitle

\section{Statement and construction}\label{sec:statement}
For an integer $q\ge2$, write $[q]=\{1,\ldots,q\}$.
Let $X$ be uniform on $[q]^N$. Form $Y$
by independently keeping each symbol with probability $\rho$ and otherwise
resampling it uniformly from $[q]$. For a voting rule $f:[q]^N\to\Delta_q$,
where $\Delta_q$ is the probability simplex on $[q]$, define its noise
stability and the influence of voter $i$ on output coordinate $j$ by
\[
 \Stab_\rho(f)=\E\langle f(X),f(Y)\rangle,\qquad
 \Inf_i(f_j)=\E\Var(f_j(X)\mid X_{-i}).
\]
Here $X_{-i}$ omits coordinate $i$. A rule is balanced if $\E f_j=1/q$
for every $j$. Identify each label $j$ with the unit vector $e_j$. For
a deterministic rule, $\Stab_\rho(f)=\p(f(X)=f(Y))$.

Plurality assigns equal mass to the candidates with the largest vote
count. Write $P_q$ for its limiting noise stability as $N\to\infty$,
with $\rho$ implicit. The Plurality is Stablest conjecture
\cite[Section~4.2]{KKMO}, in the formulation of Isaksson and Mossel
\cite[Conjecture~1.9]{IM}, asserts for $0<\rho<1$ that for each fixed
$q$ and every $\varepsilon>0$ there is a $\tau>0$ such that every balanced
rule with $\max_{i,j}\Inf_i(f_j)\le\tau$ satisfies
$\Stab_\rho(f)\le P_q+\varepsilon$.

\begin{theorem}\label{th:main}
Fix $0<\rho<1$. For every sufficiently large integer $q$ there is an
$\varepsilon_q>0$ such that for every $\tau>0$ there exist $N$ and a balanced
$f:[q]^N\to\{e_1,\ldots,e_q\}$ with
\[
 \max_{i,j}\Inf_i(f_j)\le\tau,\qquad \Stab_\rho(f)>P_q+\varepsilon_q .
\]
For $\rho=1/2$ one may take any $q$ with $\log(q-1)\ge 2000$ and
$\varepsilon_q=1/[20(q-1)^2]$. All logarithms are natural.
\end{theorem}

For each $q\ge q_0(\rho)$ the gap $\varepsilon_q$ is independent of
$\tau$. This also refutes the deterministic version of the conjecture
in \cite[Section~4.2]{KKMO}, which uses
$\Inf_i(f)=\sum_{j=1}^q\Inf_i(f_j)$. Applying the theorem with
$\tau/q$ bounds every $\Inf_i(f)$ by $\tau$. The Gaussian rule below
gives a counterexample to the Standard Simplex conjecture
\cite[Conjecture~1.4(i)]{IM} in dimension $q-1$.

\step{The Gaussian rule}
For $q\ge3$ let $m=q-1$. Call labels $1,\ldots,m$ active and reserve
label $q$. Choose $t$ by $\Phi(t)^m=1/q$, with $\Phi$ the standard
normal distribution function. For $x\in\R^m$ set
\begin{equation}\label{eq:rule}
 g(x)=
 \begin{cases}
  \argmax_{1\le i\le m} x_i,&\max_i x_i>t,\\
  q,&\max_i x_i\le t.
 \end{cases}
\end{equation}
Break ties by the smallest index. For standard Gaussian input, the last
label has probability $1/q$ and each other label has probability
$(1-1/q)/m=1/q$ by symmetry.

For large $q$, removing one score increases the probability that
the two inputs have the same maximizer. The threshold removes an
agreement only if at least one maximum lies in the bottom $1/q$ of
its distribution. Section~\ref{sec:asympt} shows that the loss is of
smaller order than the gain, even if we ignore agreements on label $q$.

\step{Relation to Lu's preprint}
Lu~\cite{Lu} also replaces one Gaussian score by a threshold chosen
for exact balance, as in \eqref{eq:rule}, and considers reserving a
fixed fraction of the labels for low maxima, as in
Section~\ref{sec:relative}. For a single reserved label, we subtract
the two agreement integrals before taking limits. This gives the
leading term of the gain on active labels in \eqref{eq:asympt} and,
at $\rho=1/2$, the explicit bound $\varepsilon_q=1/[20(q-1)^2]$
for $\log(q-1)\ge 2000$.

\section{Plurality with one fewer candidate}\label{sec:identity}
Let $(G_i,H_i)$ be independent bivariate normal pairs with standard
normal marginals and correlation $\rho$. In dimension $d$, write
$G=(G_1,\ldots,G_d)$ and $H=(H_1,\ldots,H_d)$.
Write $\phi_\rho,F_\rho$ for the joint density and distribution function of $(G_1,H_1)$,
$\phi$ for the univariate density, and $\tail=1-\Phi$. For $k\ge 2$ define
\[
 S_k=\p\!\left(\argmax_{i\le k} G_i=\argmax_{i\le k} H_i\right)
     =k\int_{\R^2}\phi_\rho(x,y)F_\rho(x,y)^{k-1}\dd x\dd y .
\]
Given $(G_1,H_1)=(x,y)$, index $1$ wins on both inputs with
probability $F_\rho(x,y)^{k-1}$. Summing over the $k$ possible common
winners gives the integral.

To identify $S_k$ with the stability of the standard simplex partition,
let $P=I-\mathbf1\mathbf1^{\mathsf T}/k$ project onto $\mathbf1^\perp$.
In an orthonormal basis of this subspace, $PG$ and $PH$ are standard
Gaussian vectors with cross-covariance $\rho I_{k-1}$. The unit vectors
$Pe_i/\sqrt{1-1/k}$ have pairwise inner products $-1/(k-1)$, and
$\langle PG,Pe_i\rangle=G_i-k^{-1}\sum_j G_j$. Maximizing the
inner product with a simplex vertex thus selects the largest coordinate. Section~\ref{sec:discrete} proves $P_k=S_k$.

Let $A_m=\p(g(G)=g(H)\le m)$ be the probability of agreement on an active label
in \eqref{eq:rule}. Its integral is that for $S_m$ restricted to
$x,y>t$. For $S_m$, $A_m$ and $S_{m+1}$, map $\R^2$ to
$\Omega=(0,m)^2$ by the same change of variables. Put
\begin{align*}
 &u=m\tail(x),\quad v=m\tail(y),\quad b=\Phi^{-1}(1-1/m),\quad s=u+v,\\
 &h=m\p(G_1>x,H_1>y),\qquad F=F_\rho(x,y)=1-(s-h)/m,\\
 &\lambda=\frac{\rho}{1+\rho},\qquad a=1-\lambda=\frac{1}{1+\rho},
 \qquad \beta=2a-1=\frac{1-\rho}{1+\rho}.
\end{align*}
In particular $0<\lambda<1/2$, $\beta>0$, and $0\le h\le\min(u,v)$.
Thus $0\le s-h\le s$. Define
\[
 C_m=\frac{\exp(\lambda b^2)}{m\sqrt{1-\rho^2}},\qquad
 R=\exp\!\left(\frac{\lambda}{2}(x^2+y^2-2b^2)
                -\frac{\rho(x-y)^2}{2(1-\rho^2)}\right).
\]
Direct division of the densities gives $\phi_\rho(x,y)/(\phi(x)\phi(y))=m C_m R$.
The absolute Jacobian is $1/(m^2\phi(x)\phi(y))$. Put
\[
 r=m\tail(t)=m(1-q^{-1/m}),\qquad B=(0,r)^2 .
\]
With $\dd u\dd v$ implicit in integrals over the new variables, we obtain
\begin{gather*}
 S_m=C_m\int_\Omega RF^{m-1},\qquad
 A_m=C_m\int_B RF^{m-1},\\
 S_{m+1}=(1+1/m)C_m\int_\Omega RF^m .
\end{gather*}
Subtract the integrals before taking limits. On $B$ write
$F^{m-1}=F^m+F^{m-1}(1-F)$. Since $m(1-F)=s-h$, this gives
\begin{equation}\label{eq:identity}
 \frac{m}{C_m}(A_m-S_{m+1})=
 \int_B RF^{m-1}(s-h)-\int_\Omega RF^m-m\int_{\Omega\setminus B}RF^m .
\end{equation}
The leading asymptotic for $S_m$ alone does not determine the sign of
this difference.

\step{An estimate for the outer region}
Let $L=\log m$ and $D=(0,4L)^2$, for $m$ large enough that $4L<m$.
Multiplying the integral for $S_{m+1}$ over $\Omega\setminus D$ by
its prefactor $(1+1/m)C_m$ gives the probability that the maximizers
coincide and at least one maximum lies below $\Phi^{-1}(1-4L/m)$.
Each maximum falls below this cutoff with probability $(1-4L/m)^{m+1}$. A union bound gives
\begin{equation}\label{eq:out}
 (m+1)\int_{\Omega\setminus D}RF^m
 \le \frac{2m}{C_m}(1-4L/m)^{m+1}\le 2m^{-2},
\end{equation}
using $C_m\ge 1/m$. The same argument with $m$ pairs gives
$\int_{\Omega\setminus D}RF^{m-1}\le 2m^{-3}$.

\section{The gain for every fixed positive correlation}\label{sec:asympt}
For $z>0$ the normal hazard function satisfies
\begin{equation}\label{eq:mills}
 z\le H(z):=\frac{\phi(z)}{\tail(z)}\le z+\frac{1}{z}.
\end{equation}
Indeed, integration by parts gives
$\tail(z)=\phi(z)/z-\int_z^\infty\phi(w)w^{-2}\dd w$, with the integral
between $0$ and $\tail(z)/z^2$. If $x,b\ge z>0$, integration of $H$ between
$b$ and $x$ gives
\begin{equation}\label{eq:hazard}
 E(u):=\frac{x^2-b^2}{2}+\log u,\qquad
 |E(u)|\le\frac{|\log u|}{z^2},\qquad E(u)\le0\ \text{if }u\le1 .
\end{equation}
Since $\log u=-\int_b^x H(w)\dd w$, the error bound follows by
integrating $0\le H(w)-w\le H(w)/z^2$ along the segment.
For $x,y\ge z$, integrating $H(w)\ge z$ between $x$ and $y$ gives
$|x-y|\le|\log u-\log v|/z$.

\step{Uniform bounds}
Choose $1+\rho<c<2$ and put $z=\sqrt{cL}$. By \eqref{eq:mills},
$m\tail(z)\ge m^{1-c/2}/[\sqrt{2\pi}(z+1/z)]>4L$ eventually. Thus on
$D$ we have $x,y,b\ge z$. Since $G_1+H_1$ has variance $2(1+\rho)$, the
normal exponential tail bound yields
\begin{equation}\label{eq:joint}
 0\le h\le m\exp[-z^2/(1+\rho)]=o(1).
\end{equation}
Set $d=(s-h)/m$. On $D$ we have $0\le d\le 8L/m\le 1/2$ for large
$m$. Since $|\log(1-d)+d|\le d^2$, for $j\in\{m-1,m\}$ we obtain
\begin{equation*}\tag{\ref*{eq:joint}a}\label{eq:uniform}
 |j\log F+s|\le h+(m-j)d+jd^2
 \le h+\frac{8L+64L^2}{m}.
\end{equation*}
Hence $F^j=\exp(-s+o(1))$ uniformly on $D$. By \eqref{eq:hazard},
\begin{equation}\label{eq:kernel}
 \begin{aligned}
 R(uv)^\lambda
 &=\exp\!\left(\lambda[E(u)+E(v)]
              -\frac{\rho(x-y)^2}{2(1-\rho^2)}\right)\\
 &\le\exp\!\left(\frac{2\lambda\log(4L)}{z^2}\right)=1+o(1).
 \end{aligned}
\end{equation}
Here $E(u)\le0$ for $u\le1$, while $E(u)\le\log(4L)/z^2$ for
$1<u<4L$, and likewise for $v$. For each fixed $u,v>0$,
$R(uv)^\lambda\to1$ by \eqref{eq:hazard} and the bound on $|x-y|$.

\step{Evaluation of the difference}
We have $r=\log q+O((\log q)^2/m)=L+o(1)$, so $B\subset D$ eventually.
Write $w(u,v)=(uv)^{a-1}\e^{-s}$ and $J=\Gamma(a)$. Extend
$RF^{m-1}(s-h)$ on $B$ and $RF^m$ on $D$ by zero to the positive
quadrant. By \eqref{eq:uniform} and \eqref{eq:kernel}, both functions
are bounded by $2(1+s)w$ for large $m$. This bound is integrable since
$a>0$. Their pointwise limits are $sw$ and $w$, respectively.
Dominated convergence and \eqref{eq:out} give
\[
 \int_B RF^{m-1}(s-h)\longrightarrow 2\Gamma(a+1)J=2aJ^2,
 \qquad \int_\Omega RF^m\longrightarrow J^2 .
\]
On $D\setminus B$ at least one of $u,v$ is at least $r$. For either
$j=m-1$ or $j=m$, symmetry and $a-1<0$ give
\begin{align*}
 m\int_{D\setminus B}RF^j
 &\le(2+o(1))mJ\int_r^\infty u^{a-1}\e^{-u}\dd u\\
 &\le(2+o(1))Jm\e^{-r}r^{a-1}=o(1),
\end{align*}
since $m\e^{-r}=\e^{L-r}\to1$ and $r\to\infty$.
The estimates outside $D$ in Section~\ref{sec:identity} therefore give
$m\int_{\Omega\setminus B}RF^j=o(1)$ for both powers.
The case $j=m$ controls the last term of \eqref{eq:identity}, giving
\begin{equation}\label{eq:asympt}
 A_m-S_{m+1}=\frac{C_m}{m}\bigl(\beta\,\Gamma(a)^2+o(1)\bigr)>0
\end{equation}
for all sufficiently large $m$. The bound for $j=m-1$ gives
$S_m-A_m=o(C_m/m)$, so
$S_m-S_{m+1}\sim\beta\Gamma(a)^2C_m/m$. The full agreement
probability of $g$ is at least $A_m$ and hence exceeds $S_q$.
\section{An explicit bound at correlation one half}\label{sec:finite}
Here $\rho=1/2$, $a=2/3$, $\lambda=1/3$ and $L=\log m\ge2000$. We show
\begin{equation}\label{eq:explicit}
 A_m-S_{m+1}>\frac{C_m}{10m}\ge\frac{1}{10m^2}.
\end{equation}
For example, $m=10^{1000}$ gives $q=10^{1000}+1$.
For a mean-one exponential random variable $Z$, strict convexity gives
$J=\Gamma(2/3)=\E Z^{-1/3}>(\E Z)^{-1/3}=1$.

\step{Bounds on the square $D$}
Set $z=\sqrt{1.8L}$. Since $\sqrt{2\pi}(z+1/z)<5\sqrt L$,
\eqref{eq:mills} gives $m\tail(z)\ge\e^{0.1L}/(5\sqrt L)>4L$.
The last inequality holds at $L=2000$ and $\e^{0.1L}/L^{3/2}$
increases thereafter. Thus $x,y,b\ge z$ on $D$ and \eqref{eq:joint}
gives $h\le\e^{-0.2L}\le\e^{-400}$. Since $L^2\e^{-L}$ decreases
on this range, \eqref{eq:uniform} gives, for $j=m-1,m$,
\[
 |j\log F+s|<10^{-4},\qquad
 0.999\,\e^{-s}\le F^j\le 1.001\,\e^{-s}.
\]
As $\log(4L)/L$ decreases and $\log 8000<9$, \eqref{eq:kernel} yields
\[
 R(uv)^{1/3}\le \exp\!\left(\frac{2\log(4L)}{3z^2}\right)
 \le \e^{1/600}\le\frac{600}{599}<1.002 .
\]
Also $\log q\le L+1/m$, so $(\log q)^2/(2m)<0.001$.
Applying $\theta-\theta^2/2\le1-\e^{-\theta}\le\theta$ at $\theta=(\log q)/m$ gives
\[
 L-0.001<\log q-(\log q)^2/(2m)\le r\le\log q<4L .
\]
On $T=[\e^{-10},10]^2\subset B$, \eqref{eq:hazard} gives
$|x-y|\le(10+\log 10)/z<13/z$. Consequently,
\[
 R(uv)^{1/3}\ge\exp\!\left(-\frac{20+13^2}{3z^2}\right)
 \ge 1-\frac{7}{400}>0.98 .
\]

\step{Positive contribution}
The zeroth and first moments of $u^{-1/3}\e^{-u}$ on $(0,\infty)$ are
$J$ and $2J/3$. The amounts omitted on restriction to $[\e^{-10},10]$ are at most
\[
 \tfrac32\e^{-20/3}+\e^{-10}<0.003,\qquad
 \tfrac35\e^{-50/3}+11\e^{-10}<0.001 ,
\]
respectively, by direct integration at zero and comparison with
$\e^{-u}$ and $u\e^{-u}$ at infinity. For the numerical bounds one
can use $\e^3>20$ and $\e^{2/3}>5/3$. Thus
\[
 \int_T s w\ge 2(J-0.003)(2J/3-0.001)>1.32J^2.
\]
Since $s-h\ge0$ and $\int_T h w\le\e^{-400}J^2$, the first term of
\eqref{eq:identity} satisfies
\begin{align*}
 \int_B RF^{m-1}(s-h)
 &\ge 0.98\cdot0.999\int_T (s-h)w\\
 &>0.98\cdot0.999(1.32-\e^{-400})J^2>1.29J^2 .
\end{align*}

\step{Negative contributions}
On $D$, $RF^m\le1.01w$. Using $r>12^3$ and $m\e^{-r}<\e^{0.001}$,
\begin{align*}
 \int_D RF^m + m\int_{D\setminus B} RF^m
 &\le 1.01J^2+2.02\,mJ\e^{-r} r^{-1/3}\\
 &\le\left(1.01+\frac{2.02\,\e^{0.001}}{12}\right)J^2 .
\end{align*}
By \eqref{eq:out} the contribution outside $D$ is at most
$2m^{-2}<0.001J^2$. Since $\e^{0.001}\le1000/999$, the right-hand side
of \eqref{eq:identity}, divided by $J^2$, exceeds
\[
 1.29-1.01-\frac{2.02}{12}\cdot\frac{1000}{999}-0.001>0.11.
\]
As $J>1$, this proves \eqref{eq:explicit}.

\section{Exactly balanced rules on finite electorates}\label{sec:discrete}
Fix $q$ and $\rho$ as the number of voters tends to infinity.

\step{The plurality benchmark}
For plurality on $N$ voters, center the vector of counts at $(N/q)\mathbf1$
and scale it by $\sqrt{q/N}$. For the two electorates $X,Y$, the multivariate
central limit theorem gives a jointly Gaussian limit with marginal covariance
$P=I-\mathbf1\mathbf1^{\mathsf T}/q$ and cross-covariance $\rho P$.
Indeed, one vote contributes the centered vector $e_{X_i}-\mathbf1/q$ with
covariance $P/q$, and the conditional expectation of its noisy counterpart
is $\rho$ times this vector. The limit has the law of $(PG,PH)$ for $q$
independent pairs as in Section~\ref{sec:identity}. Projection subtracts
a common scalar from every score. Each difference of two distinct scores
has variance $2$ in the limit, so the closed set of ties in either vector
has limiting measure zero. The inner product of the two plurality
outputs is bounded and continuous off this set. Its expectation therefore
converges to $S_q$, proving $P_q=S_q$ as in \cite[Theorem~8]{KKMO}.

The next lemma uses the block construction of \cite[Theorem~7.4]{IM}.
For partitions with boundaries in finitely many hyperplanes, we can
keep the output deterministic and attain exact balance by relabeling
a vanishing fraction of strings.

\begin{lemma}\label{lem:transfer}
Let $g:\R^d\to[q]$ be measurable with $\p(g(G)=j)=1/q$ for all $j$.
Suppose $g$ is constant on each component of the complement of a finite
union of affine hyperplanes. There are exactly balanced deterministic
rules $f_k:[q]^{dk}\to\{e_1,\ldots,e_q\}$ such that, as $k\to\infty$,
\[
 \max_{i,j}\Inf_i((f_k)_j)\to0,\qquad
 \Stab_\rho(f_k)\to\p(g(G)=g(H)).
\]
\end{lemma}
\begin{proof}
Use $N=dk$ voters in $d$ disjoint blocks of size $k$. For a uniform symbol $U$,
let $\xi(U)=(q\mathbf1_{\{U=1\}}-1)/\sqrt{q-1}$, of mean zero and variance one.
Use scores
\[
 W_\ell(X)=k^{-1/2}\sum_{i\text{ in block }\ell}\xi(X_i),
 \qquad f^0(X)=e_{g(W(X))}.
\]
Since $\E[\xi(Y_i)\mid X_i]=\rho\,\xi(X_i)$, the two scores in
each block have covariance $\rho$. Distinct blocks are independent.
The multivariate central limit theorem gives
\[
 (W(X),W(Y))\ \Rightarrow\ (G,H).
\]
All boundary hyperplanes have Gaussian measure zero. The label probabilities
therefore tend to $1/q$, and agreement tends to $\p(g(G)=g(H))$.

Let $X^{(i)}$ resample coordinate $i$ independently and let
$\mathcal H$ be the union of the hyperplanes. Resampling moves $W$
by at most $q/\sqrt{k(q-1)}$ in Euclidean norm. If the output changes,
the line segment joining the two score vectors meets $\mathcal H$.
For any fixed $b>0$, the displacement is at most $b$ for all large $k$.
The Portmanteau theorem for the closed $b$-neighborhood gives
\[
 \limsup_{k\to\infty}\max_{i\le dk}
 \p\bigl(f^0(X)\ne f^0(X^{(i)})\bigr)
 \le \p\bigl(\mathrm{dist}(G,\mathcal H)\le b\bigr).
\]
The right-hand side tends to zero as $b\downarrow0$. For any scalar
function $h$, conditional independence given $X_{-i}$ gives
$\Inf_i(h)=\tfrac12\E[(h(X)-h(X^{(i)}))^2]$. Summing over the output
coordinates of a deterministic rule $f$ yields
\[
 \sum_j\Inf_i(f_j)=\p\bigl(f(X)\ne f(X^{(i)})\bigr).
\]
Thus $\max_i\sum_j\Inf_i(f^0_j)\to0$.

Each label must occur on exactly $q^{N-1}$ strings. In a fixed order,
move strings from overfull labels to deficient ones until every count
equals this integer. This gives $f_k$. The number moved is the sum
of the initial excesses, so the fraction changed is
\[
 \eta_k=\tfrac12\sum_{j=1}^q
 \left|\p(f^0(X)=e_j)-1/q\right|=o(1).
\]
For either pair $(X,Y)$ or $(X,X^{(i)})$, both marginals are uniform.
The probability that at least one endpoint was relabeled is at most
$2\eta_k$. Hence the stability and each sum of influences above change
by at most $2\eta_k$. Each summand is nonnegative, proving both limits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The discontinuities of \eqref{eq:rule} lie on $x_i=t$ and
$x_i=x_j$ for $i\ne j$, so Lemma~\ref{lem:transfer} applies.
For sufficiently large $q$ take $\varepsilon_q=(A_m-S_q)/2>0$
by \eqref{eq:asympt}. At $\rho=1/2$ and $\log m\ge2000$,
\eqref{eq:explicit} gives $A_m-S_q>2\varepsilon_q$ for
$\varepsilon_q=1/(20m^2)$. In either case the limiting stability is at
least $A_m\ge P_q+2\varepsilon_q$. Given $\tau>0$, choose $k$ so that
the maximum influence is at most $\tau$ and the stability differs
from its limit by less than $\varepsilon_q$. Then
$\Stab_\rho(f_k)>P_q+\varepsilon_q$.
\end{proof}

\step{A construction with integer comparisons}
For a string $x$ let $M(x)$ be the largest count of symbol $1$ in
any block. Order the strings by increasing $M(x)$, breaking ties
lexicographically. Assign the first $q^{N-1}$ strings to label $q$.
On all other strings choose the least index of a maximizing block,
as in \eqref{eq:rule}. Since $\max_\ell W_\ell(x)$ is an increasing
affine function of $M(x)$, the two reserve sets are initial segments
of the same order. Their symmetric difference has mass
\[
 \left|\p\bigl(\max_\ell W_\ell(X)\le t\bigr)-1/q\right|=o(1).
\]
Outside this difference the two rules coincide. Each active label
therefore still has mass $1/q+o(1)$. Balancing just these labels
changes another $o(1)$ fraction of the strings, so the same bounds
on stability and influences apply.

\section{Reserving a fixed fraction of the labels}\label{sec:relative}
Reserving a fixed fraction of the labels gives a multiplicative gap
independent of $q$.

\begin{proposition}\label{pr:ratio}
For each fixed $0<\rho<1$ there is a constant $\kappa_\rho>0$ such that,
for all sufficiently large $q$ and every $\tau>0$, one can choose a deterministic
balanced rule with $\max_{i,j}\Inf_i(f_j)\le\tau$ and stability greater than
$(1+\kappa_\rho)P_q$.
\end{proposition}
\begin{proof}
Fix $\mu>0$, put $\delta=\e^{-\mu}$ and now let $m=\lfloor(1-\delta)q\rfloor$.
For $q$ large enough that $m\ge2$, put $\delta_q=1-m/q$ and choose
$t$ by $\Phi(t)^m=\delta_q$. If the largest of the first $m$ scores
exceeds $t$, choose the least maximizing index. Otherwise use score
$m+1$ to select one of the $q-m$ reserve labels. Cut the real line
at $\Phi^{-1}(j/(q-m))$, $1\le j<q-m$, assigning each cut point to
the interval on its left. Label the intervals $m+1,\ldots,q$ in order.
The extra pair
$(G_{m+1},H_{m+1})$ has correlation $\rho$ and is independent of the
first $m$ pairs. Active and reserve labels have respective masses
$(1-\delta_q)/m=1/q$ and $\delta_q/(q-m)=1/q$.

Since $\delta\le\delta_q<\delta+1/q$, the active-label agreement
probability satisfies
\[
 A_{m,q}=C_m\int_{(0,r_q)^2}RF^{m-1},\qquad
 r_q=m(1-\delta_q^{1/m})=-\log\delta_q+O_\mu(1/m)\to\mu.
\]

The indicators of $(0,r_q)^2$ converge almost everywhere to the indicator
of $(0,\mu)^2$. Apply dominated convergence as in Section~\ref{sec:asympt}.
For $S_q$ use the estimate following \eqref{eq:out} with $q$ in place
of $m$ to control the tail. This gives
\[
 \frac{A_{m,q}}{C_m}\longrightarrow
 \left(\int_0^\mu u^{a-1}\e^{-u}\dd u\right)^2,\qquad
 \frac{S_q}{C_q}\longrightarrow \Gamma(a)^2 .
\]
For $b_k=\Phi^{-1}(1-1/k)$, \eqref{eq:mills} gives
$1/k=(\phi(b_k)/b_k)(1+O(b_k^{-2}))$. Taking logarithms yields
$b_k^2=2\log k-2\log b_k-\log(2\pi)+o(1)$, so $b_k\sim\sqrt{2\log k}$.
Substitution in $C_k$ gives
\[
 C_k\sim\frac{k^{-\beta}(4\pi\log k)^{-\lambda}}{\sqrt{1-\rho^2}}.
\]
Thus $S_q\sim C_q\Gamma(a)^2$ agrees with \cite[Corollary~9]{KKMO}.
Since $m/q\to1-\delta$ and $\log m/\log q\to1$, we have
$C_m/C_q\to(1-\delta)^{-\beta}$. It follows that
\[
 \frac{A_{m,q}}{S_q}\longrightarrow
 K=(1-\delta)^{-\beta}
 \left(1-\frac{\int_\mu^\infty u^{a-1}\e^{-u}\dd u}{\Gamma(a)}\right)^2.
\]
The integral in the numerator is at most $\delta\mu^{a-1}$. Choose $\mu$
large enough that $2\mu^{a-1}/\Gamma(a)<\beta$, possible because $a<1$.
If $p$ denotes the tail integral divided by $\Gamma(a)$, then
$2p<\beta\delta$. Since $0<\beta<1$, concavity gives
\[
 (1-p)^2\ge1-2p>1-\beta\delta\ge(1-\delta)^\beta.
\]
Thus $K>1$. Set $\kappa_\rho=(K-1)/3$. For all large $q$,
$A_{m,q}>(1+2\kappa_\rho)S_q$. Fix such a $q$. All boundaries lie in
finitely many hyperplanes. By Lemma~\ref{lem:transfer}, choose a block
size giving maximum influence at most $\tau$ and stability within
$\kappa_\rho S_q$ of the Gaussian value. The discrete stability is then
at least $A_{m,q}-\kappa_\rho S_q>(1+\kappa_\rho)P_q$.
\end{proof}

For example, at $\rho=1/2$ we may take $\mu=216$, since
$2\mu^{-1/3}/\Gamma(2/3)=1/(3\Gamma(2/3))<1/3=\beta$
by Section~\ref{sec:finite}. The factor $1+\kappa_\rho$ stays fixed
as $P_q\to0$.

\section*{AI disclosure}
GPT-6.3 Astra gave the proof. The authors revised and formalized it.

\end{document}